\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\usepackage[hidelinks]{hyperref}
\providecommand{\EulerEvidenceURL}{https://doi.org/10.5281/zenodo.25135676}
\newtheorem{theorem}{Theorem}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\FS}{\mathcal F}
\newcommand{\one}{\mathbf 1}

\hypersetup{pdftitle={Finite Artin factorizations of signed cyclotomic Euler products},pdfauthor={Robert Barritz}}
\PaperTitle{Finite Artin factorizations of signed cyclotomic Euler products}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{12 December 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}
Let the local factors of a Frobenian Euler product be signed rational powers of
\(1-z^r\) with \(1\le r\le R\), with weights given by independent class functions
on a finite group \(G\). We characterize when the canonical factorization into
dilated Artin \(L\)-functions is finite. Among finite-support inputs the last possible dilation is \(R\),
and a basis is indexed by conjugacy classes of cyclic subgroups together with
an integer scale. For each fixed \(g\in G\) we determine which root-of-unity
orders these inputs can produce with nonzero signed multiplicity at one dilation. The sharp maximum
is \(\max_{d\mid\ord(g)}d\lfloor R/\rad(d)\rfloor\). For abelian \(G\) and integer
local weights with finite canonical support, we also determine the least universal power that makes all
canonical Artin exponents integers.
\end{abstract}

\PaperFullLeanAssuranceStatus{This coverage refers to Theorems~1--3
and the supporting results identified in the Lean map. The worked
examples apply those results and the calculations mapped in the support.
An independent build checked the same proof sources using pinned
dependencies checked by hash. We present the theorems as candidates,
with the scope and limits of verification documented in the support.
The global identities hold on \(\Re s>1\). The denominator theorem
in this paper concerns abelian groups. No human mathematical examination has been recorded.}

\section{The finite-factorization problem}
Fix a finite group \(G\), an integer \(R\geq1\), and rational class functions
\(c_r\) for \(1\leq r\leq R\). At a Frobenius element \(g\) we prescribe the germ
\[
P_g(z)=\prod_{r=1}^R(1-z^r)^{c_r(g)}.
\]
All powers use the logarithm with value zero at \(z=0\). The classical
logarithmic factorization extracts determinants
\(\det(I-z^n\rho(g))\) at successive dilations \(n\). Our question is when
this canonical extraction terminates, and what can occur before it terminates.

Moroz's power-map recursion and its inversion \cite[\S3, (29)--(30)]{moroz}
give the starting identity. Kurokawa and Moroz obtain finite multiscale
factorizations for unitary polynomials over the integral virtual-character
ring \cite[\S2]{kurokawa}\cite[\S3, Proposition 2]{moroz}.
Alberts develops the general Frobenian extraction
\cite[Theorem 14.4 and its mod-\(m\) case, Corollary 14.5]{alberts}. The hypotheses here
permit each signed rational profile to vary independently. An AI-authored preprint submitted by Floris Alderliefste treats
single-profile residue-class families. Version 1 asks which other local
factors admit an explicit description of the surviving exponents
\cite[\S10]{ald}. The contributions below are the exact finite-support
space in this family, its single-dilation spectrum, and the abelian
denominator formula.

Repeated power maps can produce arbitrarily large dilations from
finitely many local factors. Sums along prime-power chains detect those
tails. Separating the primary parts inside each cyclic subgroup turns
vanishing of the chain sums into polynomial divisibility. The quotient
gives the basis and cutoff. Restricted to a cyclic subgroup, the basis
gives the root spectrum by character sums. Its integral coordinates
give the abelian denominator.

Put \(A_r=rc_r\), extended by zero beyond \(R\), and write
\(\Psi_df(g)=f(g^d)\). Use the character inner product linear in the
first variable. Comparison of the logarithms at degree \(j\) gives
\[
 \sum_{r\mid j}A_r=\sum_{n\mid j}\Psi_{j/n}B_n,\qquad B_n=n b_n.
\]
Indeed, the logarithmic trace of a determinant at \(z^n\) involves
\(\chi_\rho(g^{j/n})\) when \(n\mid j\). The recurrence determines the
\(B_n\) uniquely. M\"obius inversion, using \(\Psi_u\Psi_v=\Psi_{uv}\),
gives
\begin{equation}\label{extraction}
 B_n=\sum_{r\mid n}\prod_{\ell\mid n/r,\ \ell\ {\rm prime}}
           (I-\Psi_\ell)A_r .
\end{equation}
The local exponent on \(\det(I-z^n\rho(g))\) is
\(\langle b_n,\chi_\rho\rangle\). The corresponding Artin \(L\)-exponent
is its negative.

\section{Classification over a finite group}
Let \(e=\exp G\), write \(D_p=I-\Psi_p\), and put
\(\Sigma_p(m)=\sum_{j\ge0}A_{mp^j}\) for \(p\nmid m\).
We call \(m\) \(p\)-free when \(p\nmid m\).
For a positive integer \(h\), let \(\rad(h)\) be the product of its
distinct prime divisors, with \(\rad(1)=1\).
Write \(\FS(G,R)\) for the \(\mathbb Q\)-space of input families
\((c_1,\dots,c_R)\) for which the canonical output \((b_n)\) has finite support.

\begin{theorem}\label{classification}
The sequence \((b_n)\) is finitely supported exactly when
\begin{enumerate}
\item each \(c_r\) takes equal values on the generators of each cyclic subgroup;
\item \(D_p\Sigma_p(m)=0\) for every \(p\mid e\) and every \(p\)-free \(m\le R\).
\end{enumerate}
Then \(b_n=0\) for \(n>R\), and the bound is sharp. The dimension is
\[
  \dim\FS(G,R)=\sum_{[H],\,H\leq G\ {\rm cyclic}}
                   \left\lfloor R/\rad(|H|)\right\rfloor ,
\]
where \([H]\) runs over conjugacy classes of cyclic subgroups.
For a cyclic subgroup \(H\) let \(S\) be the set of primes dividing \(|H|\)
and \(d_S=\prod_{p\in S}p\). Let \(g_S\) be the \(S\)-primary part of \(g\)
inside \(\langle g\rangle\), and set
\(w_H(g)=\one_{\{\langle g_S\rangle\sim H\}}\), with \(\sim\) denoting conjugacy.
A basis consists of the inputs
\begin{equation}\label{basis}
 c_{mt}=\frac{\mu(t)}{mt}\,w_H\quad(t\mid d_S),\qquad
 1\le m\le R/d_S ,
\end{equation}
with the other entries zero. Their outputs are
\(b_{mt}=\mu(t)\Psi_t w_H/(mt)\), with the other entries zero.
Every rejected input has a progression \(n=mp^k\) on which \(B_n\) is
fixed and nonzero for all sufficiently large \(k\).
\end{theorem}

\begin{proof}
\emph{Detecting the persistent tails.}
For \(p\nmid m\) and \(p^k>R\), every admissible index \(r=dp^j\)
dividing \(mp^k\) has \(d\mid m\) and \(j<k\). Thus
\begin{equation}\label{saturation}
 B_{mp^k}=\sum_{d\mid m}
    \prod_{\ell\mid m/d,\ \ell\ {\rm prime}}D_\ell\,D_p\Sigma_p(d).
\end{equation}
This is independent of \(k\). If support is finite, induction on the
\(p\)-free integer \(m\) forces \(D_p\Sigma_p(m)=0\), since the term \(d=m\)
has coefficient the identity. This proves condition 2. For \(p>R\)
it also proves \(\Psi_p A_r=A_r\) for every \(r\le R\).
Any unit \(u\bmod e\) has a positive representative congruent to
\(1\) modulo every prime at most \(R\) outside \(e\), by the Chinese
remainder theorem. All its prime factors exceed \(R\). Composing
their power maps proves \(\Psi_u A_r=A_r\). A generator of
\(\langle g\rangle\) is a unit power modulo \(\ord(g)\), and such a
unit lifts to a unit modulo \(e\). This proves condition 1.
If condition 1 fails, some prime \(p>R\) in the factorization of
such a unit representative fails to fix an \(A_r\). Since \(r\le R<p\),
we have \(\Sigma_p(r)=A_r\), giving \(D_p\Sigma_p(r)\ne0\).
If condition 2 fails, take the prime from the failed test.
In either case take the least positive \(p\)-free \(m\) with
\(D_p\Sigma_p(m)\ne0\). All proper divisors of \(m\) are smaller and
\(p\)-free, so \eqref{saturation} gives the fixed nonzero value
\(D_p\Sigma_p(m)\) for every \(k\) with \(p^k>R\).

\emph{Separating the primary parts.}
Work now on the vector space \(V\) of rational class functions invariant
under unit powers. These are functions on conjugacy classes of cyclic
subgroups. Define \(J_pf(g)=f(g_{p'})\), deleting the \(p\)-part of \(g\).
Taking primary parts commutes with conjugation and with taking powers,
since all these primary parts are powers within \(\langle g\rangle\).
The maps \(J_p\) are commuting idempotents and commute with all
\(\Psi_d\). Split \(V=\bigoplus_S V_S\) using the projections
\[
 E_S=\prod_{p\in S}(I-J_p)\prod_{\substack{p\mid e\\p\notin S}}J_p
\]
for subsets \(S\) of the primes dividing \(e\).
A function in \(V_S\) depends on \(g_S\) and vanishes if any prime of
\(S\) is absent from the order of \(g_S\). Equivalently, \(J_pf=0\)
for \(p\in S\) and \(J_pf=f\) for \(p\mid e\) outside \(S\);
these identities give \(E_Sf=f\), proving the converse.
Evaluating at generators of subgroups
whose prime set is \(S\) now gives the basis \(w_H\) of \(V_S\).
In particular, the construction tracks conjugacy of the whole
cyclic subgroup.

On \(V_S\), \(\Psi_\ell\) is the identity for primes \(\ell\notin S\).
For \(p\in S\), a sufficiently high power of \(\Psi_p\) acts as \(J_p=0\):
raising to that power kills the \(p\)-part and preserves the generated
subgroup of the prime-to-\(p\) part. Thus \(I-\Psi_p\) is invertible on \(V_S\).

\emph{Dividing out the chain sums (the crux).}
Use monomials \([m]=\prod_p x_p^{v_p(m)}\), so that \([m][n]=[mn]\).
On \(V_S\) put \(A^S=\sum_r E_S A_r[r]\) and \(B^S=\sum_n E_SB_n[n]\).
By \eqref{extraction}, the contribution at each prime is \(I\) at
exponent zero and \(I-\Psi_\ell\) at every positive exponent. Hence,
coefficient by coefficient,
\[
 B^S=\prod_{\ell\ {\rm prime}}
       \left(I+(I-\Psi_\ell)\frac{x_\ell}{1-x_\ell}\right)A^S
     =\prod_{p\in S}\frac{I-\Psi_p x_p}{1-x_p}\,A^S .
\]
The factors for \(\ell\notin S\) act as the identity on \(V_S\).
Clearing the scalar denominators gives
\[
 \Delta_S B^S=\mathcal L_S A^S,\qquad
 \Delta_S=\prod_{p\in S}(1-x_p),\qquad
 \mathcal L_S=\prod_{p\in S}(I-\Psi_p x_p).
\]
Condition 2 and
invertibility of \(I-\Psi_p\) say that every \(p\)-chain sum of
\(A^S\) vanishes for \(p\in S\). These sums are precisely the coefficients
of \(A^S\) evaluated at \(x_p=1\): the exponents in all other
variables fix the \(p\)-free index \(m\), and the powers of \(x_p\)
run along its chain. In coordinates of \(V_S\), each \(1-x_p\) is
prime, since evaluation at \(x_p=1\) has a polynomial ring as its
quotient. These distinct prime factors therefore divide each
coordinate jointly. Write
\(A^S=\Delta_S U^S\); then \(B^S=\mathcal L_S U^S\).

If \(U^S\ne0\), let \(M\) be the largest \(m\) with \(U^S_m\ne0\).
The largest index in \(\Delta_S U^S\) is \(Md_S\), attained by a unique pair of monomials.
Thus \(U^S\) can use precisely the indices \(m\le R/d_S\), with
arbitrary coefficients in \(V_S\). The output \(B^S\) has no index
above \(R\). Setting \(c_R=1\) and all other profiles zero attains \(R\).
Taking \(U^S=[m]w_H\) gives the basis, and counting it gives the dimension.
\end{proof}

\paragraph{From local determinants to global factors.}
Let \(K/\mathbb Q\) be a finite Galois extension with group \(G\).
Choose a finite set \(\mathcal S\) of rational primes containing the
ramified primes. For \(p\notin\mathcal S\), choose an arithmetic Frobenius
\(g_p\), which acts on the residue field by \(x\mapsto x^p\).
The value of \(P_{g_p}\) is independent of the prime of \(K\) used
to choose \(g_p\), since such choices give conjugate elements.
For inputs satisfying Theorem~\ref{classification}, put
\(\alpha_{n,\rho}=\langle b_n,\chi_\rho\rangle\) for a complete list
of irreducible complex representations. The eigenvalues have modulus one.
On \(|z|<1\), the local logarithms
are given by the convergent series \(\log(1-w)=-\sum_{k\ge1}w^k/k\)
for each scalar or eigenvalue factor. Their Taylor coefficients agree
by \eqref{extraction}, so the finite local logarithm identity holds
throughout that disk. Substituting \(z=p^{-s}\) and summing gives,
on \(\Re s>1\),
\[
 \prod_{p\notin\mathcal S}P_{g_p}(p^{-s})
 =\prod_{n=1}^{R}\prod_\rho L^{\mathcal S}(ns,\rho)^{-\alpha_{n,\rho}} .
\]
Here the standard partial Artin function is the inverse-determinant
product
\[
 L^{\mathcal S}(s,\rho)=
 \prod_{p\notin\mathcal S}\det(I-p^{-s}\rho(g_p))^{-1},\qquad \Re s>1.
\]
For each factor, take the local logarithm that vanishes
at the local variable \(z=0\), sum over the retained primes, and
exponentiate the sum times the specified exponent. For fixed \(s\) on
the stated half-plane the local
logarithms are bounded by a constant times \(p^{-\Re s}\), which makes
these sums absolutely convergent and lets us sum the local identity.
The minus sign accounts for the inverse determinant in the Artin factor.
Comparison with a separately defined Artin function is conditional on
its satisfying this same Euler-product characterization.

The class functions \(b_n\) are rational and invariant under unit
powers. A cyclotomic Galois automorphism acts on character values by
the corresponding unit power, so reindexing the inner product fixes
\(\alpha_{n,\rho}\). Thus the coefficients are rational. One can
also expand \(b_n\) over \(\mathbb Q\) in cyclic-subgroup permutation
characters \cite[Proposition 7.6]{cmm}. Let \(\mathfrak P\) be the prime
above \(p\) used to choose \(g_p\). Its decomposition group is
\(D=\langle g_p\rangle\) since \(p\) is unramified.
For a cyclic subgroup \(H\), the map
\(aH\mapsto a^{-1}\mathfrak P\cap\mathcal O_{K^H}\) identifies the
\(D\)-orbits on \(G/H\) with primes above \(p\) by transitivity over
each contraction. The residue-degree tower gives the degree
\([D:D\cap aHa^{-1}]\), the orbit length \(f\).
The corresponding norm is \(p^f\), giving the determinant factor
\(1-p^{-fns}\).
This identifies the permutation Euler product with the partial
Dedekind zeta series of \(K^H\) at \(ns\), summed over nonzero integral
ideals with all prime factors above retained rational primes.
Consequently the same global product is a finite product of rational
powers of these partial zeta series, with logarithms fixed by their
Euler factors.

As an example of rejection, the \(S_3\) product in
\cite[(34)]{cmm} has \(R=3\). On the \(3\)-cycles the input
\((c_1,c_2,c_3)\) is \((-1,1,-1)\), and on the other classes it is
\((0,-1,0)\). Thus \(A_1+A_3=-4\) on the \(3\)-cycles and zero
at the identity. A \(3\)-cycle cubes to the identity. The \(p=3\)
chain at \(m=1\) gives \(B_{3^k}=-4\one_{\{3\text{-cycles}\}}\) for
\(k\ge2\), for the unramified factors with \(2\) and \(11\) set aside.
This concerns termination of the canonical local extraction. The same
authors extract zeta factors with a holomorphic remainder
in \cite[(36), \S5.5]{cmm}.

\section{The spectrum at a fixed element}
Fix \(g\) of order \(N\) and an input with finite canonical support.
At a positive dilation \(n\), define \(\sigma_n(g,\zeta)\) as the sum of the
root multiplicities of \(\det(I-z^n\rho(g))\) at \(z=\zeta\), over a
complete list of irreducibles \(\rho\) and weighted by the canonical
character coefficients at that dilation. This signed order
can be rational.
The signed order is zero unless \(\zeta^{nN}=1\). On that locus put
\(C=\langle g\rangle\) and \(\psi(g^k)=\zeta^{-nk}\).
The multiplicity of \(\zeta^{-n}\) in \(\rho(g)\) is
\(\langle\chi_\rho|_C,\psi\rangle_C\). Restricting the character
expansion of \(b_n\) to \(C\) gives
\[
 \sigma_n(g,\zeta)=\sum_\rho
 \langle b_n,\chi_\rho\rangle_G\langle\chi_\rho|_C,\psi\rangle_C
 =\langle b_n|_C,\psi\rangle_C .
\]
For finite-support inputs, \(b_n|_{\langle g\rangle}\) is invariant
under unit powers by Theorem~\ref{classification} and the extraction
formula. Changing variables by a unit power in the Fourier sum shows
that characters of the same order have the same coefficient.
Thus for such inputs the signed order at fixed \(g,n\) depends only
on \(d'=\ord(\zeta^n)\).

For example, take \(C_4=\langle g\rangle\), \(R=2\), and let \(w\)
indicate elements of order \(2\). The basis input \(c_1=w,\ c_2=-w/2\)
has \(b_1=w\) and \(b_2=-\Psi_2w/2\), supported on the order-two
element and the two generators, respectively. At \(z=i\) the first
dilation uses the character sending \(g\) to \(-i\), whose value on
\(g^2\) is \(-1\). Its signed order is \(-1/4\). The second dilation
uses the character sending \(g\) to \(-1\), whose value on both
generators is \(-1\). Its signed order is \(+1/4\). This fourth root
occurs at both dilations even though the two orders cancel in \(P_g\).

\begin{theorem}\label{spectrum}
Fix \(g\) of order \(N\) and \(n\ge1\). For \(d'\mid N\), a nonzero
signed order with \(\ord(\zeta^n)=d'\) occurs on some finite-support
input exactly when there is a squarefree \(t\mid n\) such that
\[
 p^{\,\max(v_p(d'),1)+1}\mid N\quad(p\mid t),\qquad
 (n/t)\rad(d't)\le R.
\]
For each such \(d'\) the root orders are the
positive integers \(k\) with \(k/\gcd(k,n)=d'\).
In particular the sharp maximum at \(g\), over finite-support inputs and positive dilations,
is
\begin{equation}\label{maximum}
 \max_{d\mid N} d\left\lfloor R/\rad(d)\right\rfloor.
\end{equation}
\end{theorem}

\begin{proof}
First reduce to \(C=\langle g\rangle\). Restriction commutes with both the power and
deletion maps. A cyclic basis function in \(V_S(C)\) indicates that
the \(S\)-part of an element generates a subgroup of a specified order
\(h\). On \(G\) the indicator of that same order is a sum of the
functions \(w_H\) for cyclic subgroup classes of order \(h\).
It restricts to the desired cyclic basis function, so the basis
formula realizes it at the same scale in \(G\).

The key step is to compute which Fourier coefficients survive one
power-map shift on a cyclic primary factor. On the cyclic \(p\)-primary
factor of \(C\) of order \(p^\nu\), take
\(\omega_a=\one_{\{\ord(x)=p^a\}}\), \(1\le a\le\nu\), as the basis
of the unit-power-invariant functions vanishing at the identity. The map \(\Psi_p\) shifts
\(\omega_a\) to \(\omega_{a+1}\) and kills \(\omega_\nu\).
Subtracting the two successive subgroup indicators shows that
\(\widehat\omega_a\), computed as
\(p^{-\nu}\sum_x\omega_a(x)\overline{\chi(x)}\) on the primary factor,
is, for a character of order \(p^j\),
\[
 \begin{cases}
 (p^a-p^{a-1})/p^\nu,&j\le\nu-a,\\
 -p^{a-1}/p^\nu,&j=\nu-a+1,\\
 0,&j>\nu-a+1 .
 \end{cases}
\]
Indeed a subgroup indicator has Fourier coefficient equal to its
relative size on characters trivial on that subgroup and zero elsewhere.
Consequently without \(\Psi_p\) every order \(p^j\), \(0\le j\le\nu\),
can occur. After applying \(\Psi_p\), this range becomes
\(0\le j\le\nu-1\) if \(\nu\ge2\), and the space is zero otherwise.

For a nonzero \(V_S(C)\), write \(C=\prod_{p\mid N}C_p\).
Then \(S\subseteq\{p:p\mid N\}\), and \(V_S(C)\) is the tensor product
of the shell spaces \(\operatorname{span}_{\mathbb Q}
\{\omega_a:1\le a\le v_p(N)\}\) for \(p\in S\) and the constant
spaces for \(p\notin S\). For squarefree \(t\mid d_S\), \(\Psi_t\)
acts factorwise as \(\Psi_p\) when \(p\mid t\) and as the identity
otherwise: the prime-to-\(p\) part of \(t\) acts trivially on these
unit-power-invariant spaces.

By the basis formula \eqref{basis}, the attainable \(b_n\) on the
summand \(V_S(C)\) span the spaces \(\Psi_t V_S(C)\) for
\(t\mid\gcd(n,d_S)\) and \((n/t)d_S\le R\). Fourier coefficients
multiply across the primary factors of \(C\). The coefficient is
a linear functional, so it is nonzero somewhere on the sum of the
spaces exactly when it is nonzero somewhere on one summand.
A character of order \(d'\) must be trivial on the complementary
primary factors, so its primes lie in \(S\). The primes of \(t\)
also lie in \(S\), since \(t\mid d_S\).
For \(p\mid t\), the shifted basis contributes only if at least one
shifted vector survives (\(v_p(N)\ge 2\)) and the character order is
at most \(p^{v_p(N)-1}\). Together these say
\(v_p(N)\ge \max(v_p(d'),1)+1\). For \(p\in S\) outside \(t\), the
unshifted basis imposes only \(v_p(d')\le v_p(N)\). The smallest choice is
\(S=\{p:p\mid d't\}\), with \(d_S=\rad(d't)\), and it gives the weakest
size constraint. Because the input coefficients in the basis can be
chosen independently, a nonzero coefficient in one of these spaces
is attained by some input. The relation between \(k\) and \(d'\) is
the order formula for a power of a root of unity.

For the maximum, \(k/\gcd(k,n)=d'\) implies \(k\le nd'\), and
\(k=nd'\) attains equality. With an admissible \(t\), put \(d=td'\); then \(d\mid N\)
and \(nd'=(n/t)d\le d\lfloor R/\rad(d)\rfloor\).
Conversely for each \(d\mid N\) with \(m=\lfloor R/\rad(d)\rfloor>0\),
choose \(t=1,n=m,d'=d\). The above construction attains a nonzero
signed order at a primitive \(md\)-th root. In particular, one may use
\eqref{basis} with the indicator that the \(S\)-part has order
\(h=N_S\rad(d)/d\), where \(S\) consists of the primes dividing \(d\)
and \(N_S\) is the \(S\)-part of \(N\). At dilation \(m\) the
displayed Fourier formula gives the signed order
\((-1)^{|S|}/(md)\). This indicator is a sum of the \(w_H\) with
\(|H|=h\), so it is allowed.
\end{proof}

The \(C_4\) computation shows that a single-dilation root order can
exceed \(R\) even when that contribution cancels across dilations.
To use \eqref{maximum} across the group, maximize its fixed-element
value over the orders of elements that occur in \(G\).

\section{The sharp common power in the abelian case}
For integer-valued profiles with finite canonical output support, the least common
power is the least positive integer \(D\) for which
\(D\langle b_n,\chi\rangle\in\mathbb Z\) for all inputs, \(n\) and
irreducible characters. This concerns the canonical exponents.

\begin{theorem}\label{denom}
Let \(G\) be finite abelian, with primary subgroups \(G_p\). The least
common power is
\[
 D(G,R)=\prod_{\substack{p\mid |G|\\p\le R}}\frac{|G_p|}{p}.
\]
One input attains this denominator in the coefficient of the trivial
character at dilation \(1\). In particular all canonical exponents are already
integers exactly when no prime \(p\le R\) has \(p^2\mid |G|\).
\end{theorem}

\begin{proof}
Two steps control the denominator: finite support gives the extra
factor of \(p\) in the backward telescoping sum, and the size of each power-map
fibre gives an integer factor in the character sum.
First determine the integral input lattice in the coordinates of
Theorem~\ref{classification}. In \(A^S=\Delta_S U^S\) the
coefficient \(A^S_r\) is pointwise divisible by \(r\), since
\(E_S\) preserves integer values. Division using geometric series
first shows that \(U^S_m\) is integer-valued. In fact it is pointwise
divisible by \(md_S\). For \(p\notin S\), division only changes the
index by factors prime to \(p\); thus the coefficient at \(m\)
retains divisibility by \(p^{v_p(m)}\).
For \(p\in S\) divide first by the other factors of \(\Delta_S\)
and call the result \(K\). Its coefficient \(K_j\) is divisible
by \(p^{v_p(j)}\) for the same reason. Since \(K=(1-x_p)U^S\)
and \(U^S\) is finite, telescoping gives
\[
 U^S_m=-\sum_{j\ge1}K_{mp^j}.
\]
Every term on the right has at least one more factor of \(p\) than
\(m\) does. Finiteness of \(U^S\) is essential here: it makes the last
term of the telescoping sum zero. This gives
\(p^{v_p(m)+1}\mid U^S_m\). Conversely, if each \(U^S_m\)
is divisible by \(md_S\), its contribution to \(A^S_{mt}\) is divisible
by \(mt\) for every \(t\mid d_S\). The \(w_H\) basis is integral by
evaluation on the cyclic-subgroup classes with the prescribed prime
set. Thus the integral lattice has basis obtained by taking
\(U^S=md_S[m]w_H\). Its outputs are
\(b_{mt}=\mu(t)(d_S/t)\Psi_t w_H\).

Each such output depends only on \(G_S=\prod_{p\in S}G_p\), so the
character coefficient vanishes for characters nontrivial on the
other primary factors. Within \(G_S\), \(w_H(g^t)\) is constant on
cosets of \(\Omega_t=\ker(g\mapsto g^t)\). Averaging over a coset
annihilates a character nontrivial on \(\Omega_t\). If
\(\chi|_{\Omega_t}=1\), using representatives \(x\) for the quotient gives
\[
 \langle\Psi_t w_H,\chi\rangle_{G_S}
 =\frac{|\Omega_t|}{|G_S|}
   \sum_{[x]\in G_S/\Omega_t}w_H(x^t)\overline{\chi(x)}.
\]
The summands are independent of the representatives under this
condition. The quotient sum is an algebraic integer and is rational:
it is \(|G_S|/|\Omega_t|\) times the rational character coefficient,
by the unit-power Galois argument in the local-to-global paragraph
of Section~2. It is therefore an integer.
Each \(p\mid t\) lies in \(S\), so \(G_p\) contains an element of order
\(p\) in \(\Omega_t\). Since \(t\) is squarefree, \(t\mid|\Omega_t|\).
Multiplying the normalized character sum by \(d_S/t\) therefore leaves
denominator dividing \(|G_S|/d_S\).
Every active prime is at most \(R\), so the proposed \(D\) clears
all these denominators.

For sharpness, for each \(p\mid |G|\) with \(p\le R\) choose a subgroup
\(H_p\le G_p\) of order \(p\) and write
\(w_p(g)=\one_{\{\langle g_p\rangle=H_p\}}\).
The integral singleton basis element has \(c_1=pw_p,\ c_p=-w_p\).
Its principal coefficient at dilation 1 is
\(p(p-1)/|G_p|\), with reduced denominator \(|G_p|/p\).
Summing these singleton inputs gives one input whose principal
coefficient is the sum of fractions with pairwise coprime reduced
denominators. Its reduced denominator is their product.
\end{proof}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
For a finite nonabelian group, retain integer-valued class profiles
with finite canonical support and take coefficients in the complex
irreducible character basis. The proposed expression for their least
common power is
\[
 \prod_{\substack{p\mid |G|\\p\le R}} |P_p|/p,
 \qquad P_p\text{ a Sylow }p\text{-subgroup of }G .
\]
This paper proves the denominator formula for abelian \(G\), where
the fibre argument uses the power map as a homomorphism. Related obstructions for permutation
characters and rational representations are studied in \cite{bd}.
The global identities here are on the half-plane of absolute
convergence. Questions of natural boundaries for nonabelian
Euler products require additional analytic inputs.

\paragraph{Research standard, status and verification.}
The author uses his own published research and verification protocol,
the AI Assisted Mathematical Research Public Release Standard
(AIM-R), version~2.6, editorial edition~2 \cite{aimr}.
The exposition and its readability review follow the organization and
readability guide for mathematical papers prepared with AI \cite{readability}.
Theorems~\ref{classification}, \ref{spectrum}, and \ref{denom}
are candidate results with complete written and Lean proofs. The formal development verifies the
classification for the canonical recurrence, the spectrum using actual
determinant root multiplicities at one dilation, and the least common
power with a single attaining abelian input. The companion report
\texttt{CLAIM\_MAP.md} maps the statements to Lean declarations.
The report \texttt{VERIFICATION.md} records the author-side Windows build and the independent Linux
source rebuild operated by Claude Opus~5.5. Both compiled all 173
project sources with the pinned Lean toolchain. The independent run
audited 1,588 named declarations and reproduced the compiled artifact
hashes. The current replay program checks those hashes and compares the
printed declaration and axiom transcript with the archived audit. A fresh
Linux replay for Revision~17 used the same Lean sources, pins and
reference digests. A later independent replay used the Version~1
controller, which requires UTF-8 on resume. That replay rebuilt the
proof sources and separately checked checkpoint recovery.

The local and global analytic proofs use the same canonical coefficients.
The partial Artin statement uses the Euler-product definition on the
half-plane of absolute convergence.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the research and commissioned the checks, and retains
responsibility for release and corrections. OpenAI Codex, ChatGPT and
Claude (Anthropic) contributed to derivations, exact computations,
formalization and exposition. Claude provided adversarial mathematical
reviews, including the final-cycle review of Revision~18, and a
fresh-context readability audit. The readability auditor
shared the authoring-model lineage. Claude also operated an independent
Lean source rebuild. Blind GPT reviews identified defects in diagnostic
and replay software. The support records the repairs and the scope of
each review. No human mathematical examination has been recorded.

\paragraph{Tools and computational resources.}
Exact controls use Python integer and rational arithmetic. They
check class-function recurrences, determinant multiplicities and
the abelian denominator witnesses. Formal verification uses Lean~4.19.0
and the pinned Mathlib revision recorded in the support archive. The kernel
checks use the standard Lean axioms listed in the verification report.

\paragraph{Reproducibility and supporting material.}
The editable manuscript, Lean sources and evidence accompany this paper
in the archive \texttt{Finite\_Artin\_factorizations\_V1\_support.zip}.
Start with \texttt{README.md} for the reproduction commands and
\href{\EulerEvidenceURL}{the Lean theorem and hypothesis map}
(\texttt{CLAIM\_MAP.md} inside the archive), and
\href{\EulerEvidenceURL}{the Lean rebuild instructions}
(\texttt{REPLAY.md} inside the archive).
\texttt{VERIFICATION.md} in the same archive gives the replay evidence.

\paragraph{Reuse and declarations.}
Upon publication, the original manuscript and original supporting
materials are made available under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.
Third-party materials retain their existing terms.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome at
\url{https://tally.so/r/XxVr7O}. Please include the edition and relevant
statement or page. The author preserves released editions and links
substantive corrections to the affected version.

\end{document}